\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.12in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\title{A refined asymptotic expansion for the edge count of planar lattice-walk hulls}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(V_n\) count the distinct edges of the convex hull of a centered planar lattice random walk, with a segment counted twice. For a finite-support law generating \(\mathbb Z^2\) and having positive definite covariance \(\Sigma\), we derive
\[
 \mathbb E V_n=2\log n+C+K n^{-1/2}
 -\frac{2}{\pi\sqrt{\det\Sigma}}\frac{\log n}{n}+O(n^{-1}).
\]
Both constants admit convergent directional series, and \(K>0\). The proof uses marked line-contact excursions and uniform convolution estimates, accounting explicitly for periodic walks. For the unequal-weight nearest-neighbor walk assigning \(1/3\) to each signed horizontal unit step and \(1/6\) to each signed vertical unit step, the logarithmic coefficient is \(-3\sqrt2/\pi\); exact interval arithmetic gives \(-1.82979<C<-1.82966\) and \(7.10911<K<7.10927\).
\end{abstract}
\section{Introduction}\label{introduction}

The number of edges of a planar random-walk hull grows logarithmically,
but lattice ties change its lower-order behavior. The exact edge-count
identity for planar walks without a general-position assumption is due
to Mysliuk \cite{mysliuk}. For the nearest-neighbor walk on
\(\mathbb Z^2\) with each of the four signed coordinate unit steps
having probability \(1/4\), Mysliuk's Theorem 2 gives a convergent
constant after subtraction of \(2\log n\), with remainder
\(O(\log n/\sqrt n)\). In related work He \cite{he} derives an
oriented-facet identity in higher dimensions and obtains the leading
asymptotic for uniform signed coordinate steps. Earlier numerical
investigations of convex records and hull vertex counts include Godrèche
and Luck \cite{godreche}; their lattice-walk simulations use a nonparallel first-two-step convention. The identities valid under general-position
hypotheses \cite{vysotsky,kabluchko} do not directly apply to lattice
hulls. The bridge enumeration underlying the marked excursion
calculation also has a classical antecedent in directed-lattice-path
generating functions \cite{banderier}.

We study the unequal-weight square-lattice walk and, more generally,
centered finite-support walks in their generated lattice. The result
resolves the directional correction of order \(n^{-1/2}\) and then the
correction of order \((\log n)/n\). The essential feature of the
argument is a uniform tail estimate over primitive lattice directions. A
term arising from opposing endpoint marks contributes at the same
logarithmic order as the missing zero site. Ignoring either contribution
would change the coefficient.

\section{Statement of the result}\label{statement-of-the-result}

Let \(X_1,X_2,\ldots\) be independent copies of a centered random vector
\(X\) of finite support in \(\mathbb Z^2\). Assume that the support
generates \(\mathbb Z^2\) as an additive group and that the covariance
matrix \(\Sigma\) is positive definite. Set \(S_0=0\),
\(S_k=X_1+\cdots+X_k\), and let \(V_n\) count the distinct edges of the
convex hull of \(S_0,\ldots,S_n\). A nontrivial line segment counts as
two edges and a point as zero. All logarithms are natural.

Take one primitive vector \(d\) from each pair \(\{d,-d\}\), with first
nonzero coordinate positive. Write \(p_k(v)=\Pr(S_k=v)\),
and \[
 \alpha=\frac{1}{2\pi\sqrt{\det\Sigma}},\qquad
 s_d^2=\operatorname{Var}\det(d,X),\qquad
 R=\sum_{k\ge1}\frac{p_k(0)}k,
\] \[
 b_d=\sum_{k\ge1}\sum_{j\ne0}\frac{p_k(jd)}k.
\] Define \(m_d\) as the probability that the first hit of a nonzero
point of \(\mathbb Z d\) occurs at a finite time while all preceding
transverse heights \(\det(d,S_i)\) are nonnegative. Returns to the
origin before that time are allowed. The sign of the terminal mark is
unrestricted.

\begin{theorem}
Under these hypotheses,
\[
\mathbb E V_n=2\log n+C+\frac K{\sqrt n}
-4\alpha\frac{\log n}{n}+O(n^{-1}).
\]
The constants, with $\gamma$ the Euler--Mascheroni constant, are
\[
 C=2\gamma-2R-2\sum_d(b_d-m_d),\qquad
 K=2\sqrt{2/\pi}\sum_d \frac{m_d}{s_d}>0,
\]
where both directional series converge absolutely. With
\[
 B_d(x)=\sum_{k\ge1,j\ne0}p_k(jd)x^j/k
\]
and $[x^0]$ denoting the constant Laurent coefficient (equivalently the average on the unit circle),
\[
 m_d=1-\frac{e^{-b_d}}{[x^0]\exp(-B_d(x))}.
\]
All error constants may depend on the law of $X$.
\end{theorem}

\begin{corollary}
For the walk assigning probability $1/3$ to each of $(1,0)$ and $(-1,0)$ and probability $1/6$ to each of $(0,1)$ and $(0,-1)$, $\Sigma=\operatorname{diag}(2/3,1/3)$ and $s_d^2=(d_1^2+2d_2^2)/3$. Hence
\[
 \mathbb E V_n=2\log n+C+\frac K{\sqrt n}
 -\frac{3\sqrt2}{\pi}\frac{\log n}{n}+O(n^{-1}).
\]
The limit of $\mathbb E V_n-2\log n$ is $C$. The numerical certificate described below gives
\[
 -1.82979<C<-1.82966,\qquad 7.10911<K<7.10927.
\]
\end{corollary}

The proof uses a time-and-displacement marked excursion decomposition
followed by uniform local estimates and convolution bounds. Absolute
convergence follows from the bounds established below.

\section{Setup and uniform estimates}\label{setup-and-uniform-estimates}

Use one representative per unoriented primitive line. Suppress the
direction \(d\), and put \(r=|d|\), \(s=s_d\), so
\(s^2=\operatorname{Var}\det(d,X)\),
\(\alpha=(2\pi\sqrt{\det\Sigma})^{-1}\). Thus \(s\asymp r\). Write \[
 B_k(a)=p_k(ad)/k\quad(a\ne0),\qquad
 B(z,x)=\sum_{k,a}B_k(a)z^k x^a,\quad B(z)=B(z,1),\quad b=B(1).
\] Subscripts without a mark refer to the sum over marks. Denote by
\(M(z,x)\) the series of first contacts with a nonzero line point after
any number of returns to the origin, on the nonnegative side, with time
marked by \(z\) and signed endpoint \(ad\) by \(x^a\). Write
\(M(z)=M(z,1)\) and \(m=M(1)\). All products are time convolutions and
multiply Laurent marks when present. Put \[
 A(z)=\exp(-B(z)),\qquad H(z)=[x^0]\exp(-B(z,x)),\qquad H_*=H(1).
\] One has \[
 A=(1-M)H,\qquad 0\le M_k\le B_k.
\] Indeed, let \(F(z,x)\) mark strict excursions between consecutive
line contacts, with strictly positive interior heights (a one-step move
on the line is allowed), and let \(F_0(z)=[x^0]F(z,x)\). Put
\(R(z)=\sum_{k\ge1}p_k(0)z^k/k\). Cyclic averaging over indexed starts
counts exactly the shifts at minimum normal height. If there are \(t\)
minima among the \(k\) indexed starts \(0,\ldots,k-1\), each good shift has \(t\) excursions. For a word
of length \(k\) ending on the line (total transverse displacement zero),
each indexed good shift has weight \(1/t\); averaging over all \(k\)
indexed shifts and using cyclic invariance of the product of step
probabilities and the endpoint mark gives the coefficient identity
\(-\log(1-F)=B(z,x)+R(z)\). Counting indexed shifts, rather than
distinct shifted words, also covers periodic words and zero
displacement. Since \(M(z,x)=(F(z,x)-F_0(z))/(1-F_0(z))\), factor
\(1-F(z,x)=(1-F_0(z))(1-M(z,x))\). Taking the constant mark in
\(1-F(z,x)=\exp(-R(z)-B(z,x))\) gives \(1-F_0(z)=e^{-R(z)}H(z)\), and
hence the marked ratio identity \[
 \exp(-B(z,x))=(1-M(z,x))H(z).
\] Taking nonzero marks in \(-\log(1-M(z,x))\) gives
\(0\le M_k(a)\le B_k(a)\) by coefficientwise positivity of powers of
\(M\); summing marks gives the scalar bound. For an oriented supporting line of the full walk \(S_0,\ldots,S_n\) containing an edge, let \(i\) be the index of the first visit to the line and \(j>i\) the first subsequent visit to a different point on that line, so \(S_j\ne S_i\). The marked first-contact block is the subwalk from \(S_i\) to \(S_j\). For a fixed side and block length, deletion of this block yields a shorter walk. Reinsertion takes place at the first minimum of the transverse
coordinate: the prefix is strictly above the supporting line and the
suffix is weakly above it. Translation by the block endpoint, which is
parallel to the supporting line, preserves the transverse heights.
Independence gives the product of the block and shorter-walk weights.
Reversing the order of increments separately in each excursion preserves
its endpoint and exchanges sides, so Mysliuk's Theorem 1 \cite{mysliuk},
with the two orientations accounted for, gives
\(\mathbb E V_n=2\sum_d\sum_{k\le n} M_k\).

Here and below all implied constants can depend on the fixed law. Let
\(\Lambda\) be the subgroup of \(\mathbb Z^2\) generated by differences
of points in the support of \(X\). Its rank is two since the affine span
of the support is two-dimensional by positive definite covariance; let
\(h=[\mathbb Z^2:\Lambda]\). All support points have a common class
\(g\) modulo \(\Lambda\). Because the support generates the full
lattice, the quotient \(\mathbb Z^2/\Lambda\) is cyclic of order \(h\)
generated by \(g\). Thus \(p_k(v)=0\) if \(v\not\equiv kg\pmod\Lambda\).
If the class of \(d\) has order \(h/\eta\), the condition
\(ad\equiv kg\pmod\Lambda\) allows precisely one residue class of marks
\(a\) modulo \(h/\eta\) when \(\eta\mid k\), and none otherwise. Some
sites within the allowed coset may remain unreachable at small times.

The following uniform bounds and local expansion will be used. \[
 B_k\ll (r k^{3/2})^{-1}e^{-c r^2/k},\quad
 B_k(a)\ll k^{-2},\quad \sum_k B_k(a)\ll (ra)^{-2},\quad b\ll r^{-2},
\] \[
 B_k=\frac{\eta\,1_{\eta\mid k}}{\sqrt{2\pi}\,s k^{3/2}}
 -\frac{h\alpha\,1_{h\mid k}}{k^2}
 +O((rk^2)^{-1}+r k^{-5/2})\quad(k\ge r^2).
\] Write \(Q(v)=v^{\mathsf T}\Sigma^{-1}v\) and
\(\phi(\theta)=\mathbb E e^{i\theta\cdot X}\). Fourier inversion is \[
 p_k(v)=(2\pi)^{-2}\int_{[-\pi,\pi]^2}\phi(\theta)^k e^{-i\theta\cdot v}\,d\theta .
\] The site estimate on the permitted coset is \[
 p_k(v)=\frac{h\alpha}{k}\exp(-Q(v)/(2k))
 +O\!\left(k^{-3/2}e^{-c|v|^2/k}+k^{-2}\right).
\] Off that coset the probability vanishes. The modulus-one points of
\(\phi\) are exactly the \(h\) dual characters annihilating the
differences. Near each peak \(\log|\phi|\) is bounded above by a
negative constant times squared distance to the peak, by the positive
covariance; outside these neighborhoods \(|\phi|\) is bounded strictly
below one. Thus Fourier inversion gives a point supremum \(O(1/k)\).
Splitting the walk in halves and applying bounded-step concentration to
the half reaching at least half the target distance supplies
\(p_k(v)\ll k^{-1}\exp(-c|v|^2/k)\). Summing over nonzero marks gives
the bound for \(B_k\) by Gaussian summation; summing
\(B_k(a)\ll k^{-2}\exp(-ca^2r^2/k)\) in time by integral or dyadic
comparison gives \(\sum_k B_k(a)\ll (ra)^{-2}\), and summing marks gives
\(b\ll r^{-2}\). Also \(R(1)<\infty\). At each peak the finite-support
law permits the expansion
\(\log\phi(\theta)=-\theta^{\mathsf T}\Sigma\theta/2+P_3(\theta)+O(|\theta|^4)\)
in translated coordinates, apart from the constant phase, with \(P_3\)
homogeneous cubic. Taylor expansion after scaling by \(\sqrt k\) gives a
Gaussian plus a cubic times a Gaussian divided by \(\sqrt k\), with
integrated error \(O(k^{-1})\) in scaled variables. Indeed for scaled
norm at most \(k^{1/12}\) the error is bounded by
\(C k^{-1}(|u|^4+|u|^6)e^{-c|u|^2}\), with exponentially small outer
integral. On the allowed coset all peaks add. Transforming the cubic
gives a polynomial times a Gaussian. The resulting site error is
\(O(k^{-3/2}e^{-c|v|^2/k}+k^{-2})\). Use this only within the reachable
radius \(O(k)\), where the line contains \(O(k/r)\) sites for
\(k\ge r^2\). Extend only the Gaussian main term beyond this radius. For
each allowed mark progression \(j\equiv a_0\pmod{h/\eta}\), the leading
Gaussian sum is \[
 \sum_{j\equiv a_0\,(\mathrm{mod}\,h/\eta)}
 e^{-j^2 Q(d)/(2k)}
 =\frac{\sqrt{2\pi k}}{(h/\eta)\sqrt{Q(d)}}+O(r/\sqrt k).
\] This is the integral divided by the spacing, with error obtained by
integrating Taylor's remainder over centered cells of bounded width and
using the \(L^1\) norm of the second derivative. Since
\(s^2=\det(\Sigma)d^T\Sigma^{-1}d\), removing mark zero gives the
displayed formula.

Use \(\bar T=\sum_{k>n}T_k\). Summing by residue classes gives,
uniformly for \(r\le\sqrt n\), \[
 \bar B=\sqrt{2/\pi}/(s\sqrt n)-\alpha/n+O(1/(rn)+r/n^{3/2}).
\] For each site \(v\) there is just one admissible time residue modulo
\(h\). The same inversion estimate gives \[
 \sum_{k>n}p_k(v)/k=\alpha/n+O(n^{-3/2}+n^{-1}\min(1,|v|^2/n)).
\] The time period cancels in each averaged leading term. Dropping the
period in a local probability would give an incorrect estimate.

\section{The scalar quadratic defect}\label{the-scalar-quadratic-defect}

Let \(\Delta(P,Q)=\overline{PQ}-P(1)\bar Q-Q(1)\bar P\). This equals the
sum over \(1\le i,j\le n\), \(i+j>n\) of \(P_i Q_j\), less
\(\bar P\bar Q\). If the respective positive-index coefficient bounds
are \(a k^{-3/2}\) and \(c k^{-3/2}\) then \(|\Delta|\ll ac/n\), by
taking a supremum for the index above \(n/2\) and a truncated first
moment for the other. That generic bound alone would allow a spurious
logarithm after summing directions.

First take \(W_k=k^{-3/2}\). The triangular sum is \[
 2n^{-2}\sum_{i=1}^{n-1} f(i/n)+O(n^{-3/2}),\qquad
 f(x)=x^{-3/2}((1-x)^{-1/2}-1).
\] Indeed the inner integral comparison costs \(O((n-i)^{-3/2})\) for
\(i<n\), summable against \(i^{-3/2}\) at cost \(O(n^{-3/2})\), and
\(i=n\) costs the same. The normalized Riemann sum differs from the
integral by \(O(n^{-1/2})\) because \(f\) is
\(O(\operatorname{dist}(x,\{0,1\})^{-1/2})\) and its derivative is
\(O(\operatorname{dist}(x,\{0,1\})^{-3/2})\). Integrate the two end
cells separately and bound the remaining error by total variation there
divided by \(n\). Substituting \(x=\sin^2\theta\) gives
\(\int_0^1 f(x)dx=2\). Thus the triangle is \(4/n+O(n^{-3/2})\),
cancelling \(\bar W^2\) to that accuracy.

Put \(J=W/(\sqrt{2\pi}s)\) and decompose \(B=J+P+E\), where
\(P_k=(\eta 1_{\eta\mid k}-1)J_k\). Periodicity gives
\(|\sum_{i\ge u}P_i|\ll 1/(ru^{3/2})\) by summation by parts. For
\(T=B\) or \(J\), the part of the triangle with \(i>n/2\) in
\(\Delta(P,T)\) is \(O(1/(r^2 n^{3/2}))\) by summing \(P\) over an
interval for each \(j\). For \(i\le n/2\) sum \(P_i\) against
\(\sum_{j=n-i+1}^n T_j\) by parts. Its successive increments are
\(O(1/(r n^{3/2}))\), the endpoint value \(O(1/(r\sqrt n))\), and the
tail product is smaller. This gives the same bound.

Finally \(|E_k|\ll\min((r k^{3/2})^{-1},k^{-2})\). Its truncated first
moment is \(O(1+\log(n/r^2))\) when \(r\le\sqrt n\). In \(\Delta(E,T)\)
take the supremum of the factor with index above \(n/2\), using
\(O(n^{-2})\) for \(E\) and \(O(1/(rn^{3/2}))\) for \(T\). The other
factor contributes its truncated first moment. The tail product is
\(O(1/(rn^{3/2}))\). By bilinearity, \[
 |\Delta(B,B)|\ll (1+\log(n/r^2))/(r n^{3/2}).
\]

\section{Expand the numerator and denominator
separately}\label{expand-the-numerator-and-denominator-separately}

For a positive integer \(l\), \((B^l)_k\ll l^{5/2} b^{l-1}/(r k^{3/2})\)
by singling out a time at least \(k/l\). Using the generic defect bound
on \(\Delta(B^{l-1},B)\) and then induction gives \[
 |\overline{B^l}-l b^{l-1}\bar B|\ll l^{7/2} b^{l-2}/(r^2 n)\qquad(l\ge2).
\] The case \(l=2\) admits the sharper estimate just proved. Since \(b\)
is uniformly bounded, summation with factorial denominators yields \[
 \bar A=-e^{-b}\bar B+O(\varepsilon),\qquad
 \varepsilon=(r^4 n)^{-1}+(1+\log(n/r^2))/(r n^{3/2}).
\] The zero mark removes the linear term of \(H\). For \(l\ge3\) in its
expansion, a time exceeding \(n/l\) must occur in any tail term. Given
all remaining marks the selected one is prescribed, so the tail at this
mark is \(O(l/n)\). These terms together cost \(O(b^2/n)\). The
quadratic contribution equals \[
 \frac12\sum_{i+j>n,\,a\ne0} B_i(a)B_j(-a)
 =\sum_{a\ne0}\left(\sum_{i>n}B_i(a)\right)\left(\sum_{j\ge1} B_j(-a)\right)
 +O(1/(r n^{3/2})).
\] Indeed on the finite triangle use \(O(n^{-2})\) at the prescribed
large-time mark and the unrestricted truncated first moment
\(O(\sqrt n/r)\) on the other factor. On the double tail use \(O(1/n)\)
at one prescribed mark and \(O(1/(r\sqrt n))\) unrestricted. The site
estimate above, summed with weights \(\ll(ra)^{-2}\) by splitting at
\(|a|=\sqrt n/r\), proves \(\bar H=\alpha b/n+O(\varepsilon)\).

The coefficient bounds established above imply absolute convergence of
\(B(1,x)\) on the unit circle and of \(R(1)\). The nonnegative excursion
series satisfy \(F(1,1)=1-e^{-R(1)-b}<1\) and \(0\le F_0(1)\le F(1,1)\).
Therefore \(H_*=e^{R(1)}(1-F_0(1))>0\), and passage in the ratio
identity to unit time is justified. As \(m\) is a probability,
\(1-m=e^{-b}/H_*\) gives \(H_*\ge e^{-b}>0\) uniformly. Its linear term
vanishes, giving \(H_*=1+O(b^2)\). Also \(m=b+O(b^2)\), since
\(1-m=e^{-b}/H_*\). For \(k\ge1\), \(|H_k|\ll b/(rk^{3/2})\) by the same
convolution bound and absence of the linear term. Hence
\(\Delta(M,H)\ll b/(r^2n)\). Taking tails in \(A=(1-M)H\) gives \[
 \overline{B-M}=m\bar B-\frac{1-m}{H_*}\bar H+O(\varepsilon)
 =\sqrt{2/\pi}\frac{m}{s\sqrt n}-\frac{2\alpha m}{n}
 +O(\varepsilon+1/(r^3 n)).
\] Both negative terms are needed. One arises from the deleted origin,
one from opposite endpoint marks. By unit annuli the error sums to
\(O(1/n)\) over \(r\le\sqrt n\). Beyond this region \(b-m=O(r^{-4})\)
and the extended leading series tail both cost \(O(1/n)\) after the
latter's prefactor. Finally \[
 \sum_{r\le\sqrt n} m=\log n+O(1).
\] Indeed replacing \(m\) by \(b\) changes the sum by \(O(1)\) since
\(m=b+O(b^2)\) and \(b\ll r^{-2}\). Through time \(n\), all nonzero
endpoints belong to precisely one primitive line, so the unrestricted
sum is \(H_n-\sum_{k\le n}p_k(0)/k=\log n+O(1)\), with \(H_n\) the
harmonic sum. Omitting directions of length greater than \(\sqrt n\)
costs at most
\(\sum_{k\le n}\mathbb E|S_k|^2/(kn)=\operatorname{tr}\Sigma\). The
retained later times cost \(O(\sum_{r\le\sqrt n}1/(r\sqrt n))=O(1)\) and
the origin series converges. Write \(R=\sum_{k\ge1}p_k(0)/k\). The edge
identity gives \[
 \mathbb E V_n=2H_n-2R-2\sum_d(b_d-m_d)
 +2\sum_{k>n}p_k(0)/k+2\sum_d\overline{B_d-M_d}.
\] The return tail is \(O(n^{-1})\) and \(H_n=\log n+\gamma+O(n^{-1})\).
Substitution yields the claimed expansion and convergent constants. The
two contributions of \(-\alpha m_d/n\) before doubling originate at the
deleted origin and at the cancelling endpoint marks, respectively. The
series in \(C\) converges since \(0\le b_d-m_d=O(r^{-4})\) and that in
\(K\) converges since \(m_d/s_d=O(r^{-3})\), using \(s_d\asymp r\).
Finally a nonzero one-step increment yields \(m_d>0\) for at least one
direction, so \(K>0\).

\section{Consequences and numerical
enclosure}\label{consequences-and-numerical-enclosure}

For the specified anisotropic nearest-neighbor walk, \(\det\Sigma=2/9\),
so \(-4\alpha=-3\sqrt2/\pi\). The positive \(K\) shows that
\(\mathbb E V_n-2\log n-C\) is eventually positive and asymptotic to
\(K/\sqrt n\), but gives neither an effective onset nor eventual
monotonicity. The error bound does not identify an order-\(n^{-1}\)
constant or parity-dependent limits.

For reference, here is the method of rigorous numerical enclosure used
for this particular law. Let \(c(x,y)=\sum_{k\ge1}p_k(x,y)/k\). Its
Fourier representation is the negative logarithm \(-\log(1-\phi)\) of
the complementary characteristic symbol evaluated with time discount and
then taken to unit time. For \(X=|x|>0\), \(Y=|y|\) and
\(r_0=1/\sqrt2\), factoring the symbol gives \[
 R=\log3-\frac4\pi\sum_{j\ge0}\frac{(-1)^j r_0^{2j+1}}{(2j+1)^2},
 \qquad
 c(x,y)=\frac1{\pi X}\int_0^\pi e^{-X f(v)}\cos(Yv)\,dv ,
\] where \(f(v)=2\operatorname{arsinh}(r_0\sin(v/2))\). For \(|y|>|x|\)
interchange coordinates and use \(r_0=\sqrt2\) in the integral. In the
square box of radius 64 these integrals are enclosed by exact polynomial
moments: with \(z=\sin^2(v/2)\) one has \(\cosh f=1+2r_0^2z\), and
Chebyshev identities evaluate \(e^{-Xf}\cos(Yv)\) as a polynomial
combination of \(z\) and \(\sqrt{z(1+r_0^2z)}\). The accompanying
certificate uses integer interval arithmetic throughout.

Outside the box, the Fourier integral gives the uniform estimate \[
 \left|c(x,y)-\frac{\beta}{x^2+2y^2}\right|\le\frac1{2\max(|x|,|y|)^4},
 \quad \max(|x|,|y|)\ge53,\quad \beta=\frac{\sqrt2}{\pi}.
\] Indeed \(0\le r_0v-f(v)\le (r_0+r_0^3)v^3/24\) on \(0\le v\le1\).
Replacing the exponential there by \(e^{-Xr_0v}\) gives an error after
division by \(\pi X\) bounded by \((r_0+r_0^3)/(4\pi\lambda^4 X^4)\),
where \(\lambda=r_0-(r_0+r_0^3)/24\). The remaining exponential tails
contribute less than \(0.01/X^4\) for \(X\ge53\); the first coefficient
is below \(0.48\) in both coordinate orderings.

Put \(t=\max(|d_1|,|d_2|)\), \(s=d_1^2+2d_2^2\), \(w=b_d\),
\(G=[x^0]e^{-B_d(x)}\), and write \(H=w-m_d\) and \(L=m_d/\sqrt{s}\).
For short directions use cutoff \(T=64\), \(q=\lfloor T/t\rfloor\) (not
hull time \(n\)), and \(P_i=\sum_{j>q}j^{-i}\) for \(i=2,4\). The
spatial bound gives \[
 \left|w-2\left(\sum_{1\le j\le q} c(jd)+(\beta/s)P_2\right)\right|
 \le P_4/t^4.
\] Round the lower endpoints of the computed \(c(jd)\) down to multiples
of \(10^{-24}\) for \(1\le j\le q\) and reflect these coefficients to
negative marks, obtaining a finite Laurent series \(B_0(x)\) with zero
constant term. Write \(\delta\) for the sum of the losses on the short
positive marks, \(\tau=B_d-B_0\) and \(G_0=[x^0]\exp(-B_0)\). For this
particular symmetric law the marked coefficients are real, symmetric and
nonnegative; \(\tau\) is coefficientwise nonnegative and real on the
circle. The certificate checks \(\tau(1)<1/2\) and \(w\le2\). The ratio
identity gives \(e^{-B_d}/G=1-M_d\) on the circle, and
\(0\le [x^a]M_d\le[x^a]B_d\) for \(a\ne0\). Positivity of \(e^{-B_d}/G\)
on the circle in this symmetric case and \(e^\tau\ge1+\tau\) yield the
lower bound \(G_0/G\ge1-[x^0](M_d\tau)\ge1-[x^0](B_d\tau)\). The
nonnegative coefficients of \(M_d\) and \(e^\tau\) give the upper bound
\(G_0/G\le[x^0]e^\tau\le1+e^{\tau(1)}[x^0](\tau^2)/2\le1+[x^0](B_d\tau)\).
Hence \[
 \left|\frac{G_0}{G}-1\right|
 \le[x^0](B_d\tau)
 \le2\left[\delta+\left(\frac{\beta}{s}+
 \frac1{2t^4(q+1)^2}\right)^2 P_4\right].
\] The final inequality uses the short coefficient bound
\([x^j]B_d\le w/2\le1\), the spatial error on the long coefficients, and
reflection. The exponential defining \(G_0\) is evaluated by exact
integer polynomial convolution through degree 22, with absolute
remainder at most \(8 B_0(1)^{23}/23!\) since \(B_0(1)\le w\le2\). These
enclosures bound \(1/G\) and therefore \(H=w-m_d\) and
\(L=m_d/\sqrt s\). The full derivation of the arithmetic and outward
rounding is in \texttt{anc/certificate/DERIVATION.log}, accompanying the standalone Python program \texttt{enclose.py} and archived cutoff logs \texttt{run.log} and \texttt{check52.log} in the ancillary certificate directory. For \(t>64\),
putting \(A=2\beta\zeta(2)\) gives \[
 \left|L-\frac{A}{s^{3/2}}\right|\le\frac{3.1}{t^5},
 \qquad
 \left|H-\frac{A^2/2-\beta^2\zeta(4)}{s^2}\right|\le\frac{11}{t^6}.
\] These follow by the coefficient error, the explicit expansion bound
\[
 \left|G-1-[x^0]B_d^2/2\right|\le w^3/3,
\]
and \(w\le2/t^2\). Indeed \(B_d\) has zero constant term and \(|B_d(x)|\le w<1/2\) on the unit circle, so the absolute exponential remainder after degree two is bounded by \(e^w w^3/6\le w^3/3\). The
sums of the main terms over unoriented primitive lines are computed
using \[
 \sum_d (d_1^2+2d_2^2)^{-u}
 =\frac{\zeta(u)L(u,\chi_{-8})}{\zeta(2u)}
 \qquad (u=3/2,2).
\] The identity follows from the Euclidean ring
\(\mathbb Z[\sqrt{-2}]\): unique factorization gives Euler factors for
split, inert and ramified primes (the character \(\chi_{-8}\) vanishes
on even integers and takes values \(+1,+1,-1,-1\) on residue classes
\(1,3,5,7\) modulo 8, respectively), quotienting by the two units counts
unoriented nonzero lattice pairs, and removing common integer multiples
divides by \(\zeta(2u)\). The errors are bounded using at most \(4t\)
unoriented lines on shell \(t\).

The standalone supplementary certificate encloses the short sums through
5,040 primitive directions, the infinite complement, and Euler's
constant. Using \(C=2(\gamma-R-\sum_d H)\) and
\(K=2\sqrt{6/\pi}\sum_d L\) gives the outward intervals
\([-1.8297799979,-1.8296698881]\) for \(C\) and
\([7.1091170630,7.1092610949]\) for \(K\), which imply the strict
enclosures in the corollary. The accompanying ancillary implementation, derivation and two historical cutoff logs form the numerical certificate. From the source directory, enter \texttt{anc/certificate} and run \texttt{python3 enclose.py} (cutoff 64) and \texttt{python3 enclose.py 52} (cross-check), with assertions enabled. The manifest \texttt{SHA256SUMS.log} identifies these files and the derivation. No simulation or fit enters this enclosure.

\section{Scope}\label{scope}

Neither symmetry nor aperiodicity is imposed in the theorem. If the
support generates a full-rank proper sublattice of index \(I\), express
the walks in a basis of that lattice. This invertible linear
transformation preserves hull edge counts, and the transformed
covariance has determinant \(\det\Sigma/I^2\). In ambient coordinates
the coefficient of \((\log n)/n\) is therefore
\(-2I/(\pi\sqrt{\det\Sigma})\). The index of the generated lattice
differs from the index of the difference lattice governing time
congruences. The statement does not cover drift, rank-one walks, or
arbitrary infinite-support laws.

\section{Computational evidence}
The infinite-time claim has an analytic proof; finite computations are corroborative and support the numerical enclosures only. The accompanying source includes the interval-arithmetic script, derivation and check logs.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT developed the analytic expansion and numerical enclosures. Separate AI-assisted review reconstructed the mathematical derivation and examined the numerical constants. Google's Gemini reviewed the revised analytic argument, with its assessment of the numerical enclosures conditional on the recorded interval checks. The proof has not been fully formalized in Lean.

\section*{Lean formalization}
Eighteen Lean statements verify finite convolution-tail, covariance, and marked-rotation identities, including equality of indexed contact and minimum counts. The complete probabilistic and asymptotic theorem is not formalized. The exact checked source is available in the \href{https://github.com/ZackaryLoevseth/q129-lattice-walk-hull-lean/tree/46500de04b75c43ef7f4822d47b326c618c870e7}{public Lean companion repository}; the corresponding \href{https://github.com/ZackaryLoevseth/q129-lattice-walk-hull-lean/actions/runs/52142282128}{mechanical verification workflow} is independently recorded. The Solution declarations were compiled with Lean 4.37.0-rc1 and use only standard Lean axioms.

\end{document}